\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={},pdfsubject={Computer-assisted proof. No human verification claimed.},pdftitle={Twenty-two illuminating directions for centrally symmetric convex bodies in dimension four}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\tr}{\mathsf T}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\un}{\mathbf 1}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Twenty-two illuminating directions\\[3pt]
for centrally symmetric convex bodies in $\R^4$\par}
\end{center}
\begin{abstract}
A computer-assisted argument gives eleven pairs of opposite illuminating directions for every centrally symmetric convex body in $\R^4$. It also gives a covering by $22$ translates of the body scaled by $299999/300000$. In John position, the problem reduces to covering the intersection of the contact strips by eleven open cylinders of radius less than one. Three contact pairs are selected using their weights and the signs of their inner products. A quadratic inequality accounts for the other contacts. This leaves three real parameters in the geometric computation.
\end{abstract}

\section{Introduction}
A vector $d$ illuminates a point $x$ on the boundary of a convex body
$K$ if $x+sd\in\operatorname{int}K$ for some $s>0$. Write $I(K)$
for the least number of directions illuminating the entire boundary.
The illumination form of Hadwiger's covering conjecture
\cite{Boltyanski,Hadwiger} asks whether $I(K)\le 2^n$ for every
convex body in $\R^n$. The cube needs all $2^n$ directions, since
each vertex prescribes the signs of every coordinate of an
illuminating vector.

In dimension four, Sun and Vritsiou~\cite{SV} proved the bound of
$16$ for bodies invariant under all coordinate sign changes. Under
central symmetry alone we obtain the following estimate.

\begin{theorem}\label{thm}
Every centrally symmetric convex body $K\subset\R^4$ can be illuminated
by eleven pairs of opposite directions. Moreover, $K$ can be covered by
$22$ translates of $(1-1/300000)K$.
\end{theorem}

Arman, Bondarenko and Prymak~\cite{ABP} obtained the bound of $72$
using lattice coverings, and Pieck~\cite{Pieck} obtained $60$ by a
spherical covering in John position. Prymak~\cite{Prymak} used the
edges of a minimum-volume circumscribed parallelotope to obtain
$32$. Xiang~\cite{Xiang} refined this construction to give $30$ by
removing one pair of directions.

\heading{Idea of the proof}
A line through the origin supplies two opposite directions. If
a boundary point is closer than one to that line, moving parallel
to the line can bring it inside the unit ball. A bound on the
circumradius alone loses information about which points could
be far from the origin. We use the contact weights of the John
ellipsoid to restrict those points. One finite calculation selects
three useful contact pairs. A second supplies eleven lines for
every allowed triple.

\heading{Verification files}
The two calculations use exact arithmetic. Section~\ref{reproduction}
gives the commands and a digest identifying the programs and data.
\begin{center}
\url{https://github.com/andriyprm/illumination22}
\end{center}

\vfill
\noindent\rule{.32\linewidth}{.4pt}\par
{\footnotesize\noindent
\textit{16 December 2026.}\quad
\textit{2020 Mathematics Subject Classification.} Primary 52A20, Secondary 52C17.\par
\noindent\textit{Key words and phrases.} Illumination number, Hadwiger's
covering conjecture, central symmetry, John ellipsoid.\par
\smallskip
\noindent\textbf{Origin and curation.} OpenAI's ChatGPT generated the
argument, exposition, programs and certificates in response to prompts
and discussion with Andriy Prymak. Andriy Prymak curates this note
and claims no authorship.\par
\noindent\textbf{No human verification.} The curator has not verified
the argument, programs or certificates. All reported checks were
automated. No human verification, formal verification or peer review
is claimed.\par}
\newpage
\section{From illumination to eleven lines}
Both assertions are affine invariant. Put $K$ in John position, so its
maximum-volume inscribed ellipsoid is the Euclidean unit ball $B$
centered at $0$. By John's theorem
\cite[Theorem~3.1]{Ball} there are unit contact normals $u_i$ and
positive weights $\lambda_i$ such that
\begin{equation}\label{john}
 B\subseteq K\subseteq P=\{x:|\ip{u_i}{x}|\le1,\ 1\le i\le m\},
 \qquad \sum_{i=1}^m\lambda_i u_i u_i^\tr=I_4 .
\end{equation}
Each $u_i$ represents a contact pair. We may take $m\le10$ since
symmetric matrices of order four form a space of dimension ten.
Vary the weights along a linear dependence until one vanishes and
repeat. Taking traces and
evaluating on $u_i$ gives $\sum\lambda_i=4$ and $\lambda_i\le1$.
Also $\norm{x}^2=\sum\lambda_i\ip{u_i}{x}^2\le4$ on $P$.

It suffices to find eleven unit vectors $v_j$ such that, writing
$T(x)=\max_j|\ip{v_j}{x}|$ and $\alpha=24999/25000$, we have
\begin{equation}\label{goal}
 T(x)\ge \norm{x}/3\quad(x\in\R^4),\qquad
 \norm{x}^2-T(x)^2<\alpha\quad(x\in P).
\end{equation}
Indeed, $\norm{x}^2-T(x)^2$ is the squared distance to the nearest line
$\R v_j$. For $x\in\partial K$ choose a signed vector $v=\pm v_j$ with
$t=\ip{v}{x}=T(x)$. Then $1/3\le t\le2$ and $x-tv\in\sqrt\alpha B$,
so $-v$ illuminates $x$. Moreover,
\[
 x-\tfrac13 v=\left(1-\frac1{3t}\right)x+\frac1{3t}(x-tv)
 \in\left(1-\frac{1-\sqrt\alpha}{3t}\right)K
 \subseteq \left(1-\frac1{300000}\right)K,
\]
since $1-\sqrt\alpha>(1-\alpha)/2=1/50000$. The translates centered at
$\pm v_j/3$ all contain $0$, so covering $\partial K$ covers $K$.

\heading{Why three contacts help}
For any three contacts, relabeled $1,2,3$, and $0\le w_i\le\lambda_i$,
\begin{equation}\label{deficit}
 4-\norm{x}^2=\sum_{i=1}^m\lambda_i(1-\ip{u_i}{x}^2)
 \ \ge\ \sum_{i=1}^3w_i(1-\ip{u_i}{x}^2)\qquad(x\in P).
\end{equation}
In a direction perpendicular to all three normals, the radius bound drops
from $2$ to $\sqrt{4-\sum w_i}$. We seek large weights and small
correlations.

The estimate has two distinct uses. When $x$ is close to the
common perpendicular of the three normals, the right side of
\eqref{deficit} is large. In the other directions we can still
use the individual strip inequalities. More precisely, the set
we need to cover is contained in
\[
 \left\{x\in\R^4:
 \begin{array}{l}
 |\ip{u_i}{x}|\le1\quad (1\le i\le3),\\[2pt]
 \norm{x}^2\le 4-\sum_{i=1}^3 w_i+\sum_{i=1}^3 w_i\ip{u_i}{x}^2
 \end{array}\right\}.
\]
Up to an orthogonal transformation this region depends only on
the three weights and the three pairwise inner products. For each
of nine weight choices we shall cover a whole range of inner
products. The next lemma links the two calculations.

\heading{An example}
For the cube $[-1,1]^4$ take the four coordinate normals with
weight one. With the first three contacts and their full weights
the quadratic inequality reduces to $x_4^2\le1$. Thus in this
case it recovers precisely the missing strip. In general it keeps
some information from as many as seven omitted contact pairs.
\newpage
\section{Choosing the contacts}
Write $p_{ab}=\ip{u_a}{u_b}$, $q_{ab}=p_{ab}^2$ and $\kappa=1.55$.
For three distinct indices put
\[
 F_{abc}=q_{ab}+q_{bc}+q_{ca}+\kappa p_{ab}p_{bc}p_{ca}.
\]
Reversing a normal leaves $F$ unchanged. A negative product permits a larger
sum of squares at fixed $F$. All decimals are exact.

\begin{lemma}\label{select}
There is a triple with weights $x\ge y\ge z$, $x\ge.4$ and $z\ge.2$,
whose $F$ is strictly below the entry in the following table.
\[
\begin{array}{c|ccccc}
 z &[.2,.25)&[.25,.3)&[.3,.345)&[.345,.375)&[.375,1]\\ \hline
 y<.375   &.31 &.365 &.42 &.47 & - \\
 y\ge.375 &.38 &.43  &.48 &.50 &.53
\end{array}
\]
\end{lemma}
\begin{proof}
Keep the $n$ contacts of weight at least $.2$, including a largest
one, now indexed by $0$, of weight $h\ge.4$. We have $n\ge3$ since
$2+8(.2)<4$. Their total weight $S$ satisfies
$4-(10-n)/5\le S\le4$. Suppose every eligible triple fails the strict
inequality. Sums in this section are over retained contacts unless
otherwise indicated.

Number the five intervals from $1$ to $H=5$. Write $j(k)$ for the
interval of $\lambda_k$. Let $T_{ij}$ be the table entry for two
weights in intervals $i,j$, taken in decreasing order, and a third
weight at least $.4$. This works even when the third weight is not
largest, since all weights at least $.4$ lie in interval $H$.
For each $i$, denote the number and total weight of its contacts
\emph{other than $0$} by $m_i,X_i$. Omit empty groups in sums.

\heading{A lower bound for one pair}
Take distinct $a,b$ with weights $v\ge.4$ and $w$, respectively,
and $j(b)=i$. Then
\begin{equation}\label{pair}
 0\le\sum_{k\ne a,b}\lambda_k(F_{abk}-T_{i,j(k)})
 \le D(v,w)q_{ab}-N_i(v,w),
\end{equation}
where
\begin{align*}
 D(v,w)&=S+\kappa-(2+\kappa)(v+w),\\
 N_i(v,w)&=T_{iH}h+\sum_j T_{ij}X_j-2+(1-T_{iH})v+(1-T_{ii})w .
\end{align*}
Indeed, over the full family $\sum_k\lambda_k p_{ak}p_{bk}=p_{ab}$
by \eqref{john}. Hence the full sum of $\lambda_k F_{abk}$ for
$k\ne a,b$ equals $2-v-w+[4+\kappa-(2+\kappa)(v+w)]q_{ab}$.
Each omitted contact has $F_{abk}\ge q_{ab}$ since
$\kappa|p_{ab}p_{ak}p_{bk}|\le2|p_{ak}p_{bk}|\le q_{ak}+q_{bk}$.
We can therefore replace $4$ by $S$ for an upper bound. Subtracting
the table entries gives \eqref{pair}.

Put $f_i(v,w)=0$ if $N_i(v,w)\le0$ and $f_i(v,w)=N_i(v,w)/D(v,w)$
otherwise. Then $q_{ab}\ge f_i(v,w)$. On $[0,v]\times[0,w]$ for a feasible pair either $N_i\le0$ throughout or $D>0$ throughout
by \eqref{pair}. In the latter case $(N_i)_+$ and $1/D$ are nonnegative,
nondecreasing and convex in each argument separately. The same holds
for their product and for $w f_i(v,w)$. Thus we may lower either weight,
and for $a$ outside group $i$ and $.4\le v\le\lambda_a$, Jensen gives
\begin{equation}\label{jensen}
 \sum_{b\in i}\lambda_b q_{ab}\ge
 \sum_{b\in i}\lambda_b f_i(v,\lambda_b)\ge X_i f_i(v,X_i/m_i).
\end{equation}
In particular, set $\Delta_b=q_{0b}-f_{j(b)}(h,\lambda_b)\ge0$ for $b\ne0$.
Evaluating \eqref{john} on $u_0$ yields
\begin{equation}\label{budget}
 0\le\sum_{b\ne0}\lambda_b\Delta_b
 \le R:=1-h-\sum_i X_i f_i(h,X_i/m_i).
\end{equation}

\newpage
\noindent\textbf{The signs of the inner products.}\enspace
When $R$ is small, \eqref{budget} limits the excess in \eqref{pair}.
Suppose $m_H\ge2$. Select the $r=\min(3,m_H)$ largest members of
group $H$ together with $0$, forming a set $A$. Suppose each selected
weight is at least $\ell\ge.4$ and the average of any two is at
least $\mu\ge\ell$. Since $f_H$ depends only on the sum
of its arguments, any $d\le f_H(\mu,\mu)$ bounds every $q_{ab}$ in
$A$ from below. Use the following test when
\[
 d>1/9,\qquad E=3d+\kappa d\sqrt d-T_{HH}>0 .
\]
If $p_{0b}p_{bc}p_{c0}>0$ for distinct $0,b,c\in A$, then
$F_{0bc}-T_{HH}\ge E+\Delta_b+\Delta_c$. Since the numerator in
$f_H(h,\lambda_b)$ is positive, \eqref{pair} gives
\[
 D(h,\ell)\Delta_b\ge\ell(E+\Delta_b+\Delta_c)
\]
and likewise for $c$. Adding forces $D(h,\ell)>2\ell$ and, since
$\ell(\Delta_b+\Delta_c)\le R$,
\begin{equation}\label{positive}
 (D(h,\ell)-2\ell)R\ge 2\ell^2 E.
\end{equation}
If \eqref{positive} fails, orient the selected normals so that
$p_{0b}<0$ for $b\ne0$ in $A$. Every triangle through $0$ in $A$
has negative product, so all pairwise inner products are at most
$-\sqrt d<-1/3$. This rules out $r=3$, since the sum of four such
unit vectors would have negative squared norm.

For $r=2$, apply \eqref{john} to the three normals in $A$ and to
their sum $s$. The four squared norms total $3+\norm{s}^2\le6-6\sqrt d$.
For a retained contact $k$ outside $A$ in group $i$, let $x,y,z$
be its inner products with the three normals, ordered so that $xy\ge0$.
Each square is at least $f_i(\ell,\lambda_k)$, so
\[
 x^2+y^2+z^2+(x+y+z)^2\ge x^2+y^2+\tfrac12(x+y)^2
 \ge4 f_i(\ell,\lambda_k).
\]
Each contact in $A$ contributes at least $1+2d$ before weighting.
Summing and using \eqref{jensen} gives the necessary inequality
\begin{equation}\label{negative}
 (1+2d)(h+X_H)+4\sum_{i<H}X_i f_i(\ell,X_i/m_i)
 \le6-6\sqrt d .
\end{equation}

\heading{Finite verification}
The program \texttt{verify\_selection.py} considers $3\le n\le10$
and every multiplicity vector with $\sum m_i=n-1$. Enclose $h$ in
$[.4,1]$ and each $X_i$ in $m_i$ times its closed interval, keeping
the assigned table entries. Tighten the box $L\le(h,X_1,\dots,X_H)\le U$
using the bounds on $S$ and $X_j\le m_jh$ for the highest occupied
group $j$. For the sign test use
\[
 \ell=\frac{L_H-(r-1)U_0}{m_H-r+1},\qquad
 \mu=\frac{L_H-(r-2)U_0}{m_H-r+2}.
\]
Indeed, discard the largest $r-1$ or $r-2$ weights of group $H$.
The largest remaining weight or the mean of the two largest remaining
weights is at least the remaining mean.

Use lower endpoints for the masses and arguments in $N_i$, and
the same arguments in $D$ with $S=\min(4,\sum_{j=0}^H U_j)$.
For a nonpositive lower numerator use zero. Otherwise the upper
denominator must be positive and division gives a lower bound for
$f_i$. The code caps the bound at $2$ and uses $2$ also in the
infeasible case, since $q_{ab}\le1$. Use these lower bounds and $L$
in the nonnegative sums of \eqref{budget} and \eqref{negative}.
The code uses integer arithmetic and rounds bounds outwards in
millionths, using integer square root to bound $\sqrt d$ from below.

Exclude a box if $R<0$. When $\ell,d,E$ meet the stated conditions
and \eqref{positive} fails, exclude it if $r=3$ or \eqref{negative}
fails. Bisect the widest remaining coordinate, counting the width
of $h$ three times. All $1\,323$ initial boxes meeting the sum bounds
are resolved in $52\,229$ visits, including subdivisions.
\end{proof}

\newpage
\section{A uniform estimate for a box of inner products}
Fix a triple given by Lemma~\ref{select}. Let $z_0$ be the left
endpoint of the column containing $z$. In decreasing weight order, the lower bounds in \eqref{deficit} are taken to be
\[
 (.4,z_0,z_0)\quad\text{if }y<.375,\qquad
 (.4,.375,z_0)\quad\text{if }y\ge.375 .
\]
Relabel and reverse normals so that their Gram matrix is
\[
 \Gamma=\begin{pmatrix}1&a&b\\ a&1&c\\ b&c&1\end{pmatrix},
 \qquad 0\le |c|\le b\le a<3/4 .
\]
Indeed, first order the three absolute inner products, then make the
largest two nonnegative. The bound on $a$ follows from
$a^2\le F(a,b,c):=a^2+b^2+c^2+\kappa abc<.53$.
The lower weights must follow the same permutation. The nine table
entries thus give $39$ ordered assignments, each with its threshold.

For a box of side $1/N$ in $(a,b,c)$, a certificate specifies
weights $.2\le w_i\le.4$ no larger than the assigned lower weights, a nonsingular
$3\times3$ matrix $C$ with rows $c_i$ of norm at most one, errors
$0<\delta_i\le1$, and eleven vectors $d_j\in\R^4$ of norms in $(0,1]$.
Append a zero coordinate to each $c_i$ when used in $\R^4$.
The next estimate applies to all triples in the box.

\heading{Aligning the normals}
Put $M=10^6$, $\Gamma_0=CC^\tr$ and $A=\Gamma_0^{-1}$.
The checker bounds each entry of the difference between $\Gamma_0$
and the Gram matrix at the box center by $4/M$ in absolute value.
Thus $|(\Gamma-\Gamma_0)_{ij}|\le E_{ij}$, where
\[
 E_{ij}=\frac4M+\frac{\un_{i\ne j}}{2N}.
\]
With $\norm{\cdot}_\infty$ the maximum absolute row sum, it checks
\begin{equation}\label{pert}
 \rho=\left(\frac1N+\frac{12}{M}\right)\norm{A}_\infty<1,\qquad
 \sum_{r,s} E_{ir}|A_{rs}|E_{is}\le\delta_i^2(1+\sqrt{1-\rho})^2.
\end{equation}
To see why this suffices, take $Q=(C^{-1}\Gamma C^{-\tr})^{1/2}$.
In operator norm,
\[
 \norm{Q^2-I}\le\norm{C^{-1}}^2\norm{\Gamma-\Gamma_0}
 \le\norm{A}_\infty\norm{\Gamma-\Gamma_0}_\infty\le\rho .
\]
The rows of $CQ$ have Gram matrix $\Gamma$, so we may use them
as the actual normals after an orthogonal change of coordinates.
Since
\[
 CQ-C=(\Gamma-\Gamma_0)C^{-\tr}(Q+I)^{-1},
\]
the second test in \eqref{pert} bounds the squared norm of row $i$
before the last factor. This factor has norm at most
$(1+\sqrt{1-\rho})^{-1}$, giving $\norm{u_i-c_i}\le\delta_i$.

\heading{A common outer bound}
For $x\in P$ write $s=|\ip{u_i}{x}|\le1$. The component of $c_i$
perpendicular to $u_i$ has norm at most $\delta_i$, so
$|\ip{c_i}{x}|\le s+\delta_i\sqrt{4-s^2}\le1+\sqrt3\,\delta_i$
by monotonicity. Also $s^2-\ip{c_i}{x}^2\le4\delta_i$, since $\big|s-|\ip{c_i}{x}|\big|\le2\delta_i$ and we need only consider
$|\ip{c_i}{x}|<s$. Thus \eqref{deficit} implies
\begin{equation}\label{outer}
 |\ip{c_i}{x}|\le L_i:=1+\frac{\lceil1.733M\delta_i\rceil}{M},
 \quad \norm{x}^2\le D_0+\sum_{i=1}^3w_i\ip{c_i}{x}^2,\quad
 D_0=4-\sum_{i=1}^3 w_i(1-4\delta_i).
\end{equation}

\newpage
\section{Why vertices and edges suffice}
For the eleven vectors of one certificate write
$t(x)=\max_j|\ip{d_j}{x}|$. Normalizing the $d_j$ to unit length
can only increase this maximum. To prove \eqref{goal} consider the
five-dimensional polytope
\[
 \mathcal P=\{(x,t): |\ip{d_j}{x}|\le t\le1.9\ (1\le j\le11),\
                       |\ip{c_i}{x}|\le L_i\ (1\le i\le3)\}.
\]
The first four $d_j$ are checked to be independent. The inequality
$\norm{x}\le3t$ is checked at the vertices, hence holds throughout
$\mathcal P$ by convexity. Scaling $(x,t(x))$ down into $\mathcal P$
gives $t(x)\ge\norm{x}/3$ for every $x$.

For the second assertion of \eqref{goal} put
\[
 G(x,t)=\norm{x}^2-t^2-\alpha,\qquad
 \phi(x)=\sqrt{D_0-\alpha+\sum_{i=1}^3 w_i\ip{c_i}{x}^2}.
\]
Since $D_0-\alpha>0$, the function $\phi$ is the norm of an affine map and hence convex. If $x\in P$ and $G(x,t(x))\ge0$, then
$t(x)\le\sqrt{4-\alpha}<1.9$ and \eqref{outer} gives $t(x)\le\phi(x)$.
Thus the point $(x,t(x))$ lies on a face $t=\pm\ip{d_j}{x}$ of
$\mathcal P$ and satisfies
\begin{equation}\label{bad}
 G(x,t)\ge0,\qquad \phi(x)-t\ge0.
\end{equation}

\begin{lemma}\label{edge}
If \eqref{bad} holds anywhere on a face $t=\pm\ip{d_j}{x}$, it holds
at a vertex or on an edge of that face.
\end{lemma}
\begin{proof}
Both functions in \eqref{bad} are convex on the face, the first
because $\norm{d_j}\le1$. Take a point satisfying \eqref{bad} in
the relative interior of a subface of least possible dimension.
If this dimension is at least two, choose a nonzero vector parallel
to the subface on which the derivative of $G$ vanishes. Choose its
sign so the derivative of $\phi-t$ is nonnegative. By convexity both
inequalities persist along this ray up to the relative boundary,
contradicting minimality.
\end{proof}

\heading{The edge test}
Write $H=t^2-\phi(x)^2$, so the second condition in \eqref{bad}
is $H\le0$. The verifier finds no vertex with $H=0$ and checks $G<0$
at every vertex with $H<0$. On an edge of a face $t=\pm\ip{d_j}{x}$,
if $H<0$ at both ends, then $G<0$ on the whole edge by convexity.
If $H>0$ at both ends, it stays positive because $\{t>\phi(x)\}$ is convex.
For opposite signs check $G<0$ also at the unique crossing $H=0$.
Convexity of $G$ then settles the whole portion with $H\le0$.

This last comparison is exact. Use homogeneous endpoints $p,q$ with
positive last coordinates and $H(p)<0<H(q)$, homogenizing both
quadratics. On $p+\tau q$ the forms $H,G$ become
$h_0+h_1\tau+h_2\tau^2$ and $g_0+g_1\tau+g_2\tau^2$, respectively.
Since $h_0<0<h_2$, there is just one positive root of $H$.
At this root the sign of $G$ is the sign of the affine polynomial
$h_2G-g_2H$. If its zero is positive, comparison with the root
requires only the sign of $H$ at this rational zero. In all other
cases its sign on $\tau>0$ is immediate.

\heading{Recovering the directions}
Let $U$ have as rows the three selected normals in their original
John coordinates, in the chosen order and with the chosen signs.
The rows of $(CQ)^{-1}U$ are orthonormal since
$UU^\tr=(CQ)(CQ)^\tr$. Complete these rows to an orthogonal
matrix $O$. Then $U=(CQ\ \ 0)O$, so a successful record gives
\[
 v_j=O^\tr d_j/\norm{d_j}\qquad(1\le j\le11)
\]
in \eqref{goal}. The illuminating directions are $\pm v_j$,
and the translation vectors are $\pm v_j/3$ in these coordinates.

\newpage
\section{Completeness of the certificate}
The accompanying \texttt{check\_cover22.cpp} checks the estimates
of Sections~4 and~5 for each record of \texttt{covers22.txt}, then
verifies that the records account for all triples allowed by
Lemma~\ref{select}. We describe the two enumerations.

\heading{Vertices and edges}
Start with the first four pairs of inequalities
$|\ip{d_j}{x}|\le t$ and $t\le1.9$. This gives a pyramid with
apex $0$ and sixteen base vertices obtained by solving
$\ip{d_j}{x}=\pm1.9$ for all sign choices. Insert the remaining
half-spaces one at a time. Each new vertex is the intersection of
the cutting hyperplane with an old edge. In dimension five its
endpoints share at least four tight inequalities. The checker keeps
the surviving vertices and tests every such pair on opposite sides
of the cut. It checks that no cut passes through a nonzero vertex,
so these vertices remain simple. The same test with a shared equality $t=\pm\ip{d_j}{x}$ finds the edges needed in Lemma~\ref{edge}.

\heading{Boxes and weights}
Start with $N=32$ and closed boxes of side $1/N$ with lower corner
$(i,j,k)/N$, where
\[
 0\le i<3N/4,\qquad 0\le j\le i,\qquad -1-j\le k\le j.
\]
These bounds cover $0\le|c|\le b\le a<3/4$ at every level. In fact
use $i=\lfloor Na\rfloor$, $j=\lfloor Nb\rfloor$ and
$k=\lfloor Nc\rfloor$ for $c\ge0$, or $k=-1-\lfloor N|c|\rfloor$
otherwise. These choices are nested under doubling $N$.

Put $a_0=i/N$, $b_0=j/N$ and let $c_0$ be the projection of
$-\kappa a_0b_0/2$ onto the $c$-interval. Then
\[
 F(a,b,c)\ge F(a_0,b_0,c_0).
\]
Indeed, for fixed $a,b$ the minimizing $c_*$ is the projection of
$-\kappa ab/2$ onto that interval. We have $|c_*|\le b$ since the
interval meets $[-b_0,b_0]$. The minimized function has partial
derivatives $2b+\kappa ac_*\ge0$ and $2a+\kappa bc_*\ge0$ on
$b_0\le b\le a\le3/4$. Decrease $b$ to $b_0$ and then $a$ to $a_0$.

For each of the $39$ assignments with threshold at least this lower
bound, require a record on this box or an ancestor with weights
componentwise at most the assigned ones. For outstanding assignments
subdivide into eight children and repeat. The check finishes by
$N=1024$, after visiting $122\,144$ boxes, of which $96\,563$ carry
data. This proves \eqref{goal} and hence Theorem~\ref{thm}.

\heading{Data format}
Each record consists of $63$ integers. In order these encode
$(N,i,j,k)$, the three $1000w_i$, the three $M\delta_i$, the nine
entries of $MC$ in row order and the eleven vectors $Md_j$, with
$M=10^6$. Testing \eqref{pert} only requires rational arithmetic,
since the square root can be isolated and the signs checked before
squaring.

\heading{Counts}
The geometric checker uses rational
arithmetic for the perturbation bounds and homogeneous integer
coordinates for vertices. The last column counts crossings on edges of the faces $t=\pm\ip{d_j}{x}$.
\[
\begin{array}{r|r|r|r}
N &\text{Records}&\text{Vertices}&\text{Crossings}\\ \hline
32 &2\,246&466\,024&215\,582\\
64 &66\,669&13\,968\,179&6\,805\,268\\
128&145\,269&30\,412\,839&14\,899\,586\\
256&51\,722&10\,747\,280&5\,254\,210\\
512&12\,530&2\,571\,796&1\,298\,520\\
1024&96&19\,610&10\,760\\ \hline
\text{Total}&278\,532&58\,185\,728&28\,483\,926
\end{array}
\]
The search for the directions need not be repeated. The rational
data in each record suffice to test the inequalities on its entire box.

\newpage
\section{Reproducing the computations}\label{reproduction}
The programs, certificate data, expected output and instructions are
available together at
\begin{center}
\url{https://github.com/andriyprm/illumination22}
\end{center}
The SHA-256 digest of the file \texttt{SHA256SUMS} identifying the
computational files used here is
\begin{center}
{\small\ttfamily 6bc254eceb6f83dc7861b70ce89c41a8c7050047703ef02718716e15284b2771}
\end{center}
On Linux with Python~3.8 or later, a C++17 compiler, GMP with its
C++ interface and the usual command-line utilities, run
\texttt{sh verify.sh} in the repository root. The script checks the
file hashes, decompresses the data, runs the two checks and compares
their output with \texttt{expected.txt}. The essential commands are
\begin{verbatim}
python3 verify_selection.py
gzip -dc covers22.txt.gz > covers22.txt
g++ -O3 -std=c++17 check_cover22.cpp -lgmpxx -lgmp -o check22
./check22 covers22.txt
\end{verbatim}

Both checks must terminate successfully. The selection program prints
the number of multiplicity vectors passing the sum test and the number of boxes
visited for each $n$. The geometric verifier prints counts by grid
level and checks all $39$ ordered weight assignments. These runs
test the finite assertions used in the argument. The mathematical
reductions and the implementations still require review.
\end{document}